\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\RR}{\mathbb R}

\newcommand{\ZZ}{\mathbb Z}
\usepackage{array}
\title[The only solid that makes a crystal]{The only solid that makes a crystal:\\ three families from the tetrahedron}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\begin{document}
\begin{abstract}
In the previous works of this series a crystal of dimension four, the one of the $24$-cell, was connected with three families of matter, but the crystal was an assumption. Here we ask if it can come from a solid. We assume two things, i.e., that the motions of a Platonic solid can be added, so that the sum of two motions is again a motion up to its size, and that the sums are the points of a crystal. The first assumption is possible only if the motions act on a spinor, where a complete turn changes the sign. Then the sums live in dimension four, three dimensions for the turns and one for the size. The spinor is decisive, because with the ordinary matrices of the rotations also the cube would give a crystal. With the spinor only the tetrahedron does it, and its crystal is the one of the $24$-cell. For the other solids the sums are dense. The tetrahedron is also the only solid whose motions have three characters of dimension one, and we show that this is not a coincidence. If the motions of a solid make a crystal, there is a prime number where their order does not matter any more. This prime is $2$, and there we find a field with four elements. Its three non-zero elements are three classes of motions, three orthogonal frames, and the three waves of our families. The identity gives a special axis, that can be the time if matter lives on the sums of the differences between two orders of the same motions. Then the rotation of the tetrahedron in space turns the three families, and it is an exact symmetry also of an action with a positive mirror. The honest counterpart is that the sum and the crystal are two assumptions, that the waves become particles only with a fermion, a wall and a mass parameter in a chosen interval, that the place of matter and the choice of the time are not forced, and that no mass and no coupling is predicted.
\end{abstract}
\maketitle

\section{Introduction and motivations}
A man walks in a large square with steps of one metre, and at each step he can choose one of four directions, as on a sheet with squares. He will always be at a crossing of a grid. The same is true if the directions are six, on a floor of triangles. But if they are eight, or five, something different happens. He can return as near as he wants to the starting point without touching it, and after a sufficient number of steps there is no place in the square that he cannot approach. The set of the directions is as regular as before, but the grid has disappeared.

In this work the directions are not the ones of a square, but the motions of a Platonic solid. In a series of works we connected the families of matter and the laws of motion with one crystal of dimension four, where each point has $24$ neighbours at the vertices of a $24$-cell \cite{C7,C9,C24}. This crystal was an assumption. In \cite{C17} we derived it from a hypercubic lattice, if its centres are points of the world and the directions are forgotten, but no Platonic solid appears among those hypotheses. Yet the $24$ vertices of the $24$-cell are the $24$ motions of a tetrahedron, written as quaternions. This is classical \cite{Cox,DV,CSm}. We take it seriously and we ask: \emph{what do we obtain if the motions of a solid can be added?}

\begin{table}[ht]\centering\small\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{3.8pt}\begin{tabular}{lccc}\toprule
 & tetrahedron & cube, octahedron & dodecahedron, icosahedron\\\midrule
motions, as quaternions & $24$ & $48$ & $120$\\
orders of the rotations & $1,2,3$ & $1,2,3,\mathbf4$ & $1,2,3,\mathbf5$\\
real sums & $\ZZ$ & $\ZZ[\sqrt2]$ & $\ZZ[\frac{1+\sqrt5}2]$\\
all the sums & \textbf{a crystal}, the $24$-cell & dense in $\RR^4$ & dense in $\RR^4$\\
largest commutative image & field with four elements & none & none\\
characters of dimension one & \textbf{three} & two & one\\\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\emph{Synoptic table. The last three lines are Theorems \ref{thm:cry} and \ref{thm:sha}, and the reason why they go together is Theorem \ref{thm:why}.}}\label{tab:syn}
\end{table}

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round]
\draw[gray!30,very thin] (1.500,0.000)--(0.750,1.299);\draw[gray!30,very thin] (1.500,0.000)--(1.498,1.325);\draw[gray!30,very thin] (1.500,0.000)--(1.148,-0.661);\draw[gray!30,very thin] (1.500,0.000)--(1.896,-0.635);\draw[gray!30,very thin] (1.500,0.000)--(-0.396,0.635);\draw[gray!30,very thin] (1.500,0.000)--(0.352,0.661);\draw[gray!30,very thin] (1.500,0.000)--(0.002,-1.325);\draw[gray!30,very thin] (1.500,0.000)--(0.750,-1.299);\draw[gray!30,very thin] (-1.500,0.000)--(-0.750,1.299);\draw[gray!30,very thin] (-1.500,0.000)--(-0.002,1.325);\draw[gray!30,very thin] (-1.500,0.000)--(-0.352,-0.661);\draw[gray!30,very thin] (-1.500,0.000)--(0.396,-0.635);\draw[gray!30,very thin] (-1.500,0.000)--(-1.896,0.635);\draw[gray!30,very thin] (-1.500,0.000)--(-1.148,0.661);\draw[gray!30,very thin] (-1.500,0.000)--(-1.498,-1.325);\draw[gray!30,very thin] (-1.500,0.000)--(-0.750,-1.299);\draw[gray!30,very thin] (1.146,0.664)--(0.750,1.299);\draw[gray!30,very thin] (1.146,0.664)--(1.498,1.325);\draw[gray!30,very thin] (1.146,0.664)--(1.148,-0.661);\draw[gray!30,very thin] (1.146,0.664)--(1.896,-0.635);\draw[gray!30,very thin] (1.146,0.664)--(-0.750,1.299);\draw[gray!30,very thin] (1.146,0.664)--(-0.002,1.325);\draw[gray!30,very thin] (1.146,0.664)--(-0.352,-0.661);\draw[gray!30,very thin] (1.146,0.664)--(0.396,-0.635);\draw[gray!30,very thin] (-1.146,-0.664)--(-0.396,0.635);\draw[gray!30,very thin] (-1.146,-0.664)--(0.352,0.661);\draw[gray!30,very thin] (-1.146,-0.664)--(0.002,-1.325);\draw[gray!30,very thin] (-1.146,-0.664)--(0.750,-1.299);\draw[gray!30,very thin] (-1.146,-0.664)--(-1.896,0.635);\draw[gray!30,very thin] (-1.146,-0.664)--(-1.148,0.661);\draw[gray!30,very thin] (-1.146,-0.664)--(-1.498,-1.325);\draw[gray!30,very thin] (-1.146,-0.664)--(-0.750,-1.299);\draw[gray!30,very thin] (-0.398,1.960)--(0.750,1.299);\draw[gray!30,very thin] (-0.398,1.960)--(1.498,1.325);\draw[gray!30,very thin] (-0.398,1.960)--(-0.396,0.635);\draw[gray!30,very thin] (-0.398,1.960)--(0.352,0.661);\draw[gray!30,very thin] (-0.398,1.960)--(-0.750,1.299);\draw[gray!30,very thin] (-0.398,1.960)--(-0.002,1.325);\draw[gray!30,very thin] (-0.398,1.960)--(-1.896,0.635);\draw[gray!30,very thin] (-0.398,1.960)--(-1.148,0.661);\draw[gray!30,very thin] (0.398,-1.960)--(1.148,-0.661);\draw[gray!30,very thin] (0.398,-1.960)--(1.896,-0.635);\draw[gray!30,very thin] (0.398,-1.960)--(0.002,-1.325);\draw[gray!30,very thin] (0.398,-1.960)--(0.750,-1.299);\draw[gray!30,very thin] (0.398,-1.960)--(-0.352,-0.661);\draw[gray!30,very thin] (0.398,-1.960)--(0.396,-0.635);\draw[gray!30,very thin] (0.398,-1.960)--(-1.498,-1.325);\draw[gray!30,very thin] (0.398,-1.960)--(-0.750,-1.299);\draw[gray!30,very thin] (-0.748,-0.025)--(0.750,1.299);\draw[gray!30,very thin] (-0.748,-0.025)--(1.148,-0.661);\draw[gray!30,very thin] (-0.748,-0.025)--(-0.396,0.635);\draw[gray!30,very thin] (-0.748,-0.025)--(0.002,-1.325);\draw[gray!30,very thin] (-0.748,-0.025)--(-0.750,1.299);\draw[gray!30,very thin] (-0.748,-0.025)--(-0.352,-0.661);\draw[gray!30,very thin] (-0.748,-0.025)--(-1.896,0.635);\draw[gray!30,very thin] (-0.748,-0.025)--(-1.498,-1.325);\draw[gray!30,very thin] (0.748,0.025)--(1.498,1.325);\draw[gray!30,very thin] (0.748,0.025)--(1.896,-0.635);\draw[gray!30,very thin] (0.748,0.025)--(0.352,0.661);\draw[gray!30,very thin] (0.748,0.025)--(0.750,-1.299);\draw[gray!30,very thin] (0.748,0.025)--(-0.002,1.325);\draw[gray!30,very thin] (0.748,0.025)--(0.396,-0.635);\draw[gray!30,very thin] (0.748,0.025)--(-1.148,0.661);\draw[gray!30,very thin] (0.748,0.025)--(-0.750,-1.299);\draw[gray!30,very thin] (0.750,1.299)--(1.498,1.325);\draw[gray!30,very thin] (0.750,1.299)--(1.148,-0.661);\draw[gray!30,very thin] (0.750,1.299)--(-0.396,0.635);\draw[gray!30,very thin] (0.750,1.299)--(-0.750,1.299);\draw[gray!30,very thin] (1.498,1.325)--(1.896,-0.635);\draw[gray!30,very thin] (1.498,1.325)--(0.352,0.661);\draw[gray!30,very thin] (1.498,1.325)--(-0.002,1.325);\draw[gray!30,very thin] (1.148,-0.661)--(1.896,-0.635);\draw[gray!30,very thin] (1.148,-0.661)--(0.002,-1.325);\draw[gray!30,very thin] (1.148,-0.661)--(-0.352,-0.661);\draw[gray!30,very thin] (1.896,-0.635)--(0.750,-1.299);\draw[gray!30,very thin] (1.896,-0.635)--(0.396,-0.635);\draw[gray!30,very thin] (-0.396,0.635)--(0.352,0.661);\draw[gray!30,very thin] (-0.396,0.635)--(0.002,-1.325);\draw[gray!30,very thin] (-0.396,0.635)--(-1.896,0.635);\draw[gray!30,very thin] (0.352,0.661)--(0.750,-1.299);\draw[gray!30,very thin] (0.352,0.661)--(-1.148,0.661);\draw[gray!30,very thin] (0.002,-1.325)--(0.750,-1.299);\draw[gray!30,very thin] (0.002,-1.325)--(-1.498,-1.325);\draw[gray!30,very thin] (0.750,-1.299)--(-0.750,-1.299);\draw[gray!30,very thin] (-0.750,1.299)--(-0.002,1.325);\draw[gray!30,very thin] (-0.750,1.299)--(-0.352,-0.661);\draw[gray!30,very thin] (-0.750,1.299)--(-1.896,0.635);\draw[gray!30,very thin] (-0.002,1.325)--(0.396,-0.635);\draw[gray!30,very thin] (-0.002,1.325)--(-1.148,0.661);\draw[gray!30,very thin] (-0.352,-0.661)--(0.396,-0.635);\draw[gray!30,very thin] (-0.352,-0.661)--(-1.498,-1.325);\draw[gray!30,very thin] (0.396,-0.635)--(-0.750,-1.299);\draw[gray!30,very thin] (-1.896,0.635)--(-1.148,0.661);\draw[gray!30,very thin] (-1.896,0.635)--(-1.498,-1.325);\draw[gray!30,very thin] (-1.148,0.661)--(-0.750,-1.299);\draw[gray!30,very thin] (-1.498,-1.325)--(-0.750,-1.299);
\draw[blue!70!black,line width=1.3pt,opacity=.65] (1.500,0.000)--(-1.500,0.000);\draw[blue!70!black,line width=1.3pt,opacity=.65] (1.146,0.664)--(-1.146,-0.664);\draw[blue!70!black,line width=1.3pt,opacity=.65] (-0.398,1.960)--(0.398,-1.960);\draw[blue!70!black,line width=1.3pt,opacity=.65] (-0.748,-0.025)--(0.748,0.025);\draw[green!45!black,line width=1.2pt,dotted,opacity=.65] (0.750,1.299)--(-0.750,-1.299);\draw[orange!90!black,line width=1.1pt,densely dashed,opacity=.65] (1.498,1.325)--(-1.498,-1.325);\draw[orange!90!black,line width=1.1pt,densely dashed,opacity=.65] (1.148,-0.661)--(-1.148,0.661);\draw[green!45!black,line width=1.2pt,dotted,opacity=.65] (1.896,-0.635)--(-1.896,0.635);\draw[orange!90!black,line width=1.1pt,densely dashed,opacity=.65] (-0.396,0.635)--(0.396,-0.635);\draw[green!45!black,line width=1.2pt,dotted,opacity=.65] (0.352,0.661)--(-0.352,-0.661);\draw[green!45!black,line width=1.2pt,dotted,opacity=.65] (0.002,-1.325)--(-0.002,1.325);\draw[orange!90!black,line width=1.1pt,densely dashed,opacity=.65] (0.750,-1.299)--(-0.750,1.299);
\shade[ball color=blue!65!cyan] (1.500,0.000) circle(.1);\shade[ball color=blue!65!cyan] (-1.500,0.000) circle(.1);\shade[ball color=blue!65!cyan] (1.146,0.664) circle(.1);\shade[ball color=blue!65!cyan] (-1.146,-0.664) circle(.1);\shade[ball color=blue!65!cyan] (-0.398,1.960) circle(.1);\shade[ball color=blue!65!cyan] (0.398,-1.960) circle(.1);\shade[ball color=blue!65!cyan] (-0.748,-0.025) circle(.1);\shade[ball color=blue!65!cyan] (0.748,0.025) circle(.1);\shade[ball color=green!65!black] (0.750,1.299) circle(.1);\shade[ball color=orange] (1.498,1.325) circle(.1);\shade[ball color=orange] (1.148,-0.661) circle(.1);\shade[ball color=green!65!black] (1.896,-0.635) circle(.1);\shade[ball color=orange] (-0.396,0.635) circle(.1);\shade[ball color=green!65!black] (0.352,0.661) circle(.1);\shade[ball color=green!65!black] (0.002,-1.325) circle(.1);\shade[ball color=orange] (0.750,-1.299) circle(.1);\shade[ball color=orange] (-0.750,1.299) circle(.1);\shade[ball color=green!65!black] (-0.002,1.325) circle(.1);\shade[ball color=green!65!black] (-0.352,-0.661) circle(.1);\shade[ball color=orange] (0.396,-0.635) circle(.1);\shade[ball color=green!65!black] (-1.896,0.635) circle(.1);\shade[ball color=orange] (-1.148,0.661) circle(.1);\shade[ball color=orange] (-1.498,-1.325) circle(.1);\shade[ball color=green!65!black] (-0.750,-1.299) circle(.1);
\draw[line width=1pt] (1.500,0.000) circle(.17);\node[font=\small,fill=white,inner sep=1pt] at (1.830,0.000) {$1$};
\draw[->,thick,red!70!black] (2.124,0.773) arc(20:80:2.260);\node[red!70!black,font=\small] at (1.633,1.946) {$w$};
\node[font=\small,anchor=west] at (3.95,2.45) {the sums that are real numbers, between $0$ and $3$};
\draw[gray!70] (3.95,1.55)--(10.85,1.55);\draw[blue!70!black,line width=1.5pt] (3.950,1.55)--(3.950,2.05);\draw[blue!70!black,line width=1.5pt] (6.250,1.55)--(6.250,2.05);\draw[blue!70!black,line width=1.5pt] (8.550,1.55)--(8.550,2.05);\draw[blue!70!black,line width=1.5pt] (10.850,1.55)--(10.850,2.05);\node[font=\small,anchor=west] at (3.95,1.25) {tetrahedron: a crystal};
\draw[gray!70] (3.95,0.05)--(10.85,0.05);\draw[orange!90!black,line width=1.5pt] (3.950,0.05)--(3.950,0.55);\draw[orange!90!black,line width=.6pt] (4.113,0.05)--(4.113,0.38);\draw[orange!90!black,line width=.6pt] (4.345,0.05)--(4.345,0.38);\draw[orange!90!black,line width=.6pt] (4.508,0.05)--(4.508,0.38);\draw[orange!90!black,line width=.6pt] (4.739,0.05)--(4.739,0.38);\draw[orange!90!black,line width=.6pt] (4.903,0.05)--(4.903,0.38);\draw[orange!90!black,line width=.6pt] (5.297,0.05)--(5.297,0.38);\draw[orange!90!black,line width=.6pt] (5.461,0.05)--(5.461,0.38);\draw[orange!90!black,line width=.6pt] (5.692,0.05)--(5.692,0.38);\draw[orange!90!black,line width=.6pt] (5.855,0.05)--(5.855,0.38);\draw[orange!90!black,line width=.6pt] (6.087,0.05)--(6.087,0.38);\draw[orange!90!black,line width=1.5pt] (6.250,0.05)--(6.250,0.55);\draw[orange!90!black,line width=.6pt] (6.413,0.05)--(6.413,0.38);\draw[orange!90!black,line width=.6pt] (6.645,0.05)--(6.645,0.38);\draw[orange!90!black,line width=.6pt] (6.808,0.05)--(6.808,0.38);\draw[orange!90!black,line width=.6pt] (7.039,0.05)--(7.039,0.38);\draw[orange!90!black,line width=.6pt] (7.203,0.05)--(7.203,0.38);\draw[orange!90!black,line width=.6pt] (7.597,0.05)--(7.597,0.38);\draw[orange!90!black,line width=.6pt] (7.761,0.05)--(7.761,0.38);\draw[orange!90!black,line width=.6pt] (7.992,0.05)--(7.992,0.38);\draw[orange!90!black,line width=.6pt] (8.155,0.05)--(8.155,0.38);\draw[orange!90!black,line width=.6pt] (8.387,0.05)--(8.387,0.38);\draw[orange!90!black,line width=1.5pt] (8.550,0.05)--(8.550,0.55);\draw[orange!90!black,line width=.6pt] (8.713,0.05)--(8.713,0.38);\draw[orange!90!black,line width=.6pt] (8.945,0.05)--(8.945,0.38);\draw[orange!90!black,line width=.6pt] (9.108,0.05)--(9.108,0.38);\draw[orange!90!black,line width=.6pt] (9.339,0.05)--(9.339,0.38);\draw[orange!90!black,line width=.6pt] (9.503,0.05)--(9.503,0.38);\draw[orange!90!black,line width=.6pt] (9.897,0.05)--(9.897,0.38);\draw[orange!90!black,line width=.6pt] (10.061,0.05)--(10.061,0.38);\draw[orange!90!black,line width=.6pt] (10.292,0.05)--(10.292,0.38);\draw[orange!90!black,line width=.6pt] (10.455,0.05)--(10.455,0.38);\draw[orange!90!black,line width=.6pt] (10.687,0.05)--(10.687,0.38);\draw[orange!90!black,line width=1.5pt] (10.850,0.05)--(10.850,0.55);\node[font=\small,anchor=west] at (3.95,-0.25) {cube, octahedron: dense};
\draw[gray!70] (3.95,-1.45)--(10.85,-1.45);\draw[green!45!black,line width=1.5pt] (3.950,-1.45)--(3.950,-0.95);\draw[green!45!black,line width=.6pt] (4.157,-1.45)--(4.157,-1.12);\draw[green!45!black,line width=.6pt] (4.286,-1.45)--(4.286,-1.12);\draw[green!45!black,line width=.6pt] (4.493,-1.45)--(4.493,-1.12);\draw[green!45!black,line width=.6pt] (4.829,-1.45)--(4.829,-1.12);\draw[green!45!black,line width=.6pt] (5.036,-1.45)--(5.036,-1.12);\draw[green!45!black,line width=.6pt] (5.164,-1.45)--(5.164,-1.12);\draw[green!45!black,line width=.6pt] (5.371,-1.45)--(5.371,-1.12);\draw[green!45!black,line width=.6pt] (5.707,-1.45)--(5.707,-1.12);\draw[green!45!black,line width=.6pt] (5.914,-1.45)--(5.914,-1.12);\draw[green!45!black,line width=.6pt] (6.043,-1.45)--(6.043,-1.12);\draw[green!45!black,line width=1.5pt] (6.250,-1.45)--(6.250,-0.95);\draw[green!45!black,line width=.6pt] (6.457,-1.45)--(6.457,-1.12);\draw[green!45!black,line width=.6pt] (6.586,-1.45)--(6.586,-1.12);\draw[green!45!black,line width=.6pt] (6.793,-1.45)--(6.793,-1.12);\draw[green!45!black,line width=.6pt] (7.129,-1.45)--(7.129,-1.12);\draw[green!45!black,line width=.6pt] (7.336,-1.45)--(7.336,-1.12);\draw[green!45!black,line width=.6pt] (7.464,-1.45)--(7.464,-1.12);\draw[green!45!black,line width=.6pt] (7.671,-1.45)--(7.671,-1.12);\draw[green!45!black,line width=.6pt] (8.007,-1.45)--(8.007,-1.12);\draw[green!45!black,line width=.6pt] (8.214,-1.45)--(8.214,-1.12);\draw[green!45!black,line width=.6pt] (8.343,-1.45)--(8.343,-1.12);\draw[green!45!black,line width=1.5pt] (8.550,-1.45)--(8.550,-0.95);\draw[green!45!black,line width=.6pt] (8.757,-1.45)--(8.757,-1.12);\draw[green!45!black,line width=.6pt] (8.886,-1.45)--(8.886,-1.12);\draw[green!45!black,line width=.6pt] (9.093,-1.45)--(9.093,-1.12);\draw[green!45!black,line width=.6pt] (9.429,-1.45)--(9.429,-1.12);\draw[green!45!black,line width=.6pt] (9.636,-1.45)--(9.636,-1.12);\draw[green!45!black,line width=.6pt] (9.764,-1.45)--(9.764,-1.12);\draw[green!45!black,line width=.6pt] (9.971,-1.45)--(9.971,-1.12);\draw[green!45!black,line width=.6pt] (10.307,-1.45)--(10.307,-1.12);\draw[green!45!black,line width=.6pt] (10.514,-1.45)--(10.514,-1.12);\draw[green!45!black,line width=.6pt] (10.643,-1.45)--(10.643,-1.12);\draw[green!45!black,line width=1.5pt] (10.850,-1.45)--(10.850,-0.95);\node[font=\small,anchor=west] at (3.95,-1.75) {dodecahedron, icosahedron: dense};
\end{tikzpicture}
\caption{\emph{Left: the $24$ motions of the tetrahedron, projected on a plane where the multiplication by the motion $w=\frac12(1+i+j+k)$ is a turn of the picture by $60^\circ$. The segments join each motion to its opposite. The three colours are the three classes modulo the half turns, i.e., the three frames of four orthogonal axes, and $w$ exchanges them cyclically. The circle marks the identity. Right: the sums of motions that are real numbers. For the tetrahedron they are the integers. For the other solids we draw only the numbers $a+b\sqrt2$ and $a+b\frac{1+\sqrt5}2$ with $|b|\leq5$, and with larger $b$ they fill the line.}}\label{fig:main}
\end{figure}

The answer is in Table \ref{tab:syn} and in Fig.~\ref{fig:main}. Only one solid gives a crystal, and it is the simplest one. The same solid is the only one with three characters, and we show that the first fact implies the second.

\emph{What was known.} The ring generated by the $24$ motions is the one of Hurwitz \cite{Hur,CSm}, and the one of the icosahedron is used for the quasicrystals \cite{MP}. That a lattice admits only few rotations is the crystallographic restriction, and the finite groups that are compatible with a ring of quaternions over the integers are classified \cite[Ch.~11, 32]{Vo}. Among them the only one of a solid is $2T$. Hence the uniqueness in Theorem \ref{thm:cry} is essentially known, and we give a direct proof. The number of the characters is in every table. In physics, the group of the tetrahedron and its double are among the favourite symmetries of the families \cite{MR,AF,FK}. Wilson \cite{Wi} suggested that the representations of the binary group of the tetrahedron could explain the three families and the handedness of the weak force. Gsponer \cite{Gs} assigned the units of Hurwitz to the particles of one family, and he suggested the $48$ motions of the cube for the three families. Ali \cite{Al} used the $24$-cell and the binary group of the tetrahedron for the mixing of the families. Thrussell \cite{Th} studies fields on the lattice of Hurwitz, and he reports that among the lattices of dimension four it is singled out by its roundness.

\emph{What we add.} We add the reading of the crystal as a sum of motions, the reason why the crystal and the three characters come together, and the exact relation with the three waves, with the time and with the positive action of \cite{C24}. We did not find these steps put together in the literature, but our search was short. The accounts are in Sec.~8.

\section{When can motions be added?}
Two rotations can be composed. Can they also be added? If a rotation is a matrix $3\times3$ the sum exists, but in general it is not a rotation, and not even a multiple of a rotation. We look for a way of representing the rotations of space where the sum of two motions is again a motion, except for a factor that gives its size. As usual in the quantum theory, we admit that a turn by $360^\circ$ is represented by $-1$, i.e., we consider the group $SU(2)$, where each rotation appears with two signs.

\begin{thm}[the sum of two motions]\label{thm:sum}
Let $\rho$ be an irreducible unitary representation of $SU(2)$, different from the trivial one, and suppose that every sum $\rho(g)+\rho(h)$ is a real multiple of some $\rho(g')$. Then $\rho$ is the spinor of dimension two. In this case also the sums with any real coefficients are multiples of motions, and they form the space $\mathbb H\simeq\RR^4$ of the quaternions.
\end{thm}
\begin{proof}
Let $d>1$ be the dimension. A multiple of a unitary matrix has eigenvalues of the same modulus. For $h=\mathrm{diag}(e^{i\theta},e^{-i\theta})$ the eigenvalues of $1+\rho(h)$ are $1+e^{im\theta}$ with $m=d-1,d-3,\dots,1-d$. We choose $\theta=\frac{\pi}{d-1}$. Then the first one is zero. If $d\geq3$ the second one has modulus $2\cos\frac{(d-3)\pi}{2(d-1)}>0$, and this is impossible. Hence $d=2$. Conversely, the matrices of $SU(2)$ are the quaternions $q=q_0+q_1i+q_2j+q_3k$ of length one, and every quaternion is a multiple of one of them.
\end{proof}

Thus the hypothesis selects at the same time the spinor and the number four, as $3+1$, i.e., three parameters for a turn and one for the size. The word irreducible is not a restriction, because in a sum each part satisfies the same request, and a spinor cannot stay together with a trivial part, where $1+\rho(-1)$ is two and not zero. The quaternion $q=\cos\vartheta+n\sin\vartheta$, where $n$ is a unit vector of $\RR^3$, is the rotation by the angle $2\vartheta$ around $n$. The rotation acts on the vectors by $x\mapsto qxq^{-1}$. We will write $\bar q$ for the conjugate, $N(q)=q\bar q$ for the square of the length, and $\mathrm{tr}(q)=q+\bar q=2q_0$.

\begin{rem}[the spinor is decisive]\label{rem:mat}
If we add the matrices $3\times3$ of the $24$ rotations of a cube we obtain matrices with integer elements, hence a discrete set also for the cube. But these sums are not motions, and they live in a space of dimension nine. Already for a half turn $R$ the matrix $1+R$ has rank one. With these matrices the tetrahedron, the cube and the octahedron would be on the same level, and only the dodecahedron and the icosahedron would be excluded, as in the usual crystals. The uniqueness that we prove in Sec.~3 depends on the spinor.
\end{rem}

\section{Only one solid makes a crystal}
Let $G$ be a finite group of unit quaternions. We denote by $\ZZ G$ the set of all the finite sums $\sum_gn_g\,g$ with integer coefficients. It is closed under the sum and the product, i.e., it is a ring. The coefficients are integers because we only repeat, add and subtract motions, and $-1$ is itself a motion for each solid. We say that $G$ \emph{makes a crystal} if $\ZZ G$ is discrete, i.e., if there is a ball around $0$ without other points of $\ZZ G$. For the five solids there are three groups of rotations, because dual solids have the same one. With the two signs they are called $2T$, $2O$ and $2I$, and they have $24$, $48$ and $120$ elements \cite{DV,CSm}.

\begin{thm}[the crystal]\label{thm:cry}
Let $G$ be a finite group of unit quaternions. The following properties are equivalent: \textup{(a)} $G$ makes a crystal; \textup{(b)} $\mathrm{tr}(g)$ is an integer for every $g\in G$; \textup{(c)} the rotations of $G$ have order $1$, $2$ or $3$. In particular, among the Platonic solids \emph{only the tetrahedron makes a crystal}. Its sums are the ring of Hurwitz
\begin{equation}\label{H} \mathcal H=\ZZ\,2T=\Bigl\{q:\ q_0,q_1,q_2,q_3\ \text{all in }\ZZ,\ \text{or all in }\ZZ+\tfrac12\Bigr\} , \end{equation}
where each point has $24$ nearest neighbours, i.e., the point plus the $24$ motions. They are the vertices of a $24$-cell. For the other solids the sums are dense in $\RR^4$.
\end{thm}
\begin{proof}
(a) implies (b). Let $\ZZ G$ be discrete and let $t=\mathrm{tr}(g)=g+g^{-1}$, that is a real number in $\ZZ G$. The real numbers of $\ZZ G$ are a discrete subgroup of $\RR$ that contains $1$, hence they are the multiples of a rational number $\frac1m$. All the powers of $t$ are among them, so that $m\,t^k$ is an integer for each $k$. This is possible only if $t$ is an integer.

(b) implies (a). For $x,y\in\ZZ G$ the number $\mathrm{tr}(x\bar y)$ is an integer, because it is a sum of traces of elements $gh^{-1}$ of $G$. In particular $2|x|^2=\mathrm{tr}(x\bar x)$ is an integer, and if $x\neq0$ then $|x|^2\geq\frac12$.

(b) is equivalent to (c). If $g$ is a rotation by the angle $2\vartheta$ then $\mathrm{tr}(g)=2\cos\vartheta$. This is an integer if and only if it is $0,\pm1,\pm2$, i.e., if the angle of the rotation is $180^\circ$, $\pm120^\circ$, or zero.

The rotations of a tetrahedron are the identity, three half turns and eight rotations of order three. The cube has rotations of order four and the icosahedron of order five, and the dual solids have the same ones. The elements of $2T$ are $\pm1,\pm i,\pm j,\pm k$ and $\frac12(\pm1\pm i\pm j\pm k)$, and their sums are \eqref{H}. If $x\in\mathcal H$ then $N(x)$ is an integer, also for half-integer components, and the elements with $N(x)=1$ are the $24$ motions. Finally, for a rotation of order four we have $t=\pm\sqrt2$, and for one by $72^\circ$ it is $t=\pm\frac{1+\sqrt5}2$. The integer combinations of $1$ and of this number are dense in $\RR$. We multiply them by $1,i,j,k$, that belong to the group of every solid, and we find that $\ZZ G$ is dense in $\RR^4$.
\end{proof}

We find it remarkable that the judgement is the opposite of the usual one. In the crystals of space the cube is at home. But its motions, if they are added, do not make a crystal, exactly because of the axes of order four.

\begin{cor}[the groups that are not solids]\label{cor:cyc}
Up to rotations, the finite groups of unit quaternions that make a crystal are the cyclic ones of order $1,2,3,4,6$, the group $Q_8=\{\pm1,\pm i,\pm j,\pm k\}$, the group $2D_3$ of order $12$, and $2T$. The only one whose rotations do not have a common invariant line in space is $2T$.
\end{cor}
\begin{proof}
This list is known \cite[Ch.~11, 32]{Vo}, and it follows from Theorem \ref{thm:cry}. By the classification of Klein the group is cyclic, or $2D_n$ with $4n$ elements and $n\geq2$, or the one of a solid. A cyclic group of order $m$ has the trace $2\cos(2\pi/m)$, that is an integer only for the listed $m$, and $2D_n$ contains a cyclic group of order $2n$, hence $n=2$ or $n=3$. The other elements of $2D_n$ are half turns and they have trace zero. The rotations of the cyclic groups and of $2D_3$ preserve a principal axis, and the half turns of $Q_8=2D_2$ preserve each of the three axes. The rotations of the tetrahedron have no common invariant line.
\end{proof}

Among the others, $Q_8$ gives the hypercubic lattice $\ZZ^4$, and $2D_3$ gives two orthogonal copies of the triangular lattice. These are crystals too, but they come from three axes, or from a polygon.

\section{Where the order of the motions does not matter}
\subsection{The commutative image} The product of motions is not commutative. We ask for the largest image of $\ZZ G$, as a ring, where the order of the factors does not matter. It is the quotient by the ideal generated by all the differences $uv-vu$. By a character we mean a homomorphism of $G$ to the complex numbers of modulus one.

\begin{thm}[the field with four elements]\label{thm:sha}
Let $G$ be the group of a solid. The largest commutative image of the ring $\ZZ G$ is zero for the cube, the octahedron, the dodecahedron and the icosahedron. For the tetrahedron it is the field $\mathbb F_4=\{0,1,\omega,\omega^2\}$ with four elements. More precisely:
\begin{itemize}
\item[(i)] the kernel is $\mathcal P=(1+i)\mathcal H$, that is the set of the elements of $\mathcal H$ with even $N$;
\item[(ii)] the motions are mapped onto the three non-zero elements, and the kernel is $Q_8$, i.e., the identity and the three half turns;
\item[(iii)] the three classes of motions are three frames, each one made of four orthogonal axes;
\item[(iv)] the group $2T$ has exactly three characters, i.e., the ones of $2T/Q_8\simeq\mathbb F_4^*\simeq\ZZ_3$.
\end{itemize}
\end{thm}
\begin{proof}
Let $S$ be a commutative image of $\ZZ G$. The commutators of the group are sent to $1$. The group of each solid has two half turns $i,j$ around orthogonal axes, and $iji^{-1}j^{-1}=-1$. Hence $2=0$ in $S$. For the cube and the icosahedron the commutators generate $2T$ and $2I$, so that also an element $u$ of order three is sent to $1$. But $u^2+u+1=0$, and in $S$ this becomes $3=0$. Together with $2=0$ it gives $1=0$, i.e., $S=0$.

For the tetrahedron let $u=\frac12(-1+i+j+k)$, that has order three. It permutes $i,j,k$ by conjugation, hence the commutators generate $Q_8$, and $\ZZ 2T$ is generated by $Q_8$ and $u$. Then $S$ is generated by the image of $u$, with $2=0$ and $u^2+u+1=0$, so that $S$ is $\mathbb F_4$ or zero. It remains to see that $\mathbb F_4$ is reached. The set $(1+i)\mathcal H$ has index $N(1+i)^2=4$ in $\mathcal H$ and its elements have even $N$. The elements $1,u,u^2$ and their differences have odd $N$, hence $0,1,u,u^2$ represent the four classes. If $x=c+(1+i)z$ then $N(x)=N(c)+N((1+i)z)+\mathrm{tr}((1+i)z\bar c)$. The last term is even, because $\mathrm{tr}((1+i)y)=2(y_0-y_1)$ and $y_0-y_1$ is an integer for $y=z\bar c\in\mathcal H$. Hence $(1+i)\mathcal H$ is the set of the elements with even $N$. Since $N$ is multiplicative it is an ideal on both sides, and in the quotient the three non-zero classes are invertible. This is $\mathbb F_4$, and we have (i) and (ii).

(iii) Two motions $u,v$ are in the same class if and only if $u\bar v\in Q_8$, i.e., if and only if their scalar product, that is the real part of $u\bar v$, is $0$ or $\pm1$. Hence each class contains eight unit vectors that are orthogonal or opposite. (iv) A character is $1$ on the commutators, thus it is a character of $2T/Q_8$, that has three elements.
\end{proof}

In simple words, \emph{if we forget the order in which the motions are made, a cube and an icosahedron leave nothing, and a tetrahedron leaves four objects.} The number three is $4-1$, as in \cite{C2}, where we asked what the four objects were.

\subsection{Why the crystal has three characters} So far the crystal and the three characters are two lines of a table. We now show that for a solid the first one implies the second. In the proof we use two classical facts on the algebras of quaternions over a number field \cite[Ch.~13, 14]{Vo}. An algebra of this type is, at each prime of the field and at each of its real embeddings, either an algebra of matrices $2\times2$ or a division algebra. In the second case we say that it is \emph{ramified} there. The first fact is that \emph{the number of the ramified places, i.e., of these primes and embeddings, is even}. The second one is that, if the algebra over $\mathbb Q$ is ramified at the prime $p$, a maximal order has an ideal at $p$ whose quotient is the field with $p^2$ elements, that is commutative. For a solid we give also a proof that uses only the crystal.

\begin{thm}[a crystal of motions has a commutative image]\label{thm:why}
Let $G$ be a finite non-abelian group of unit quaternions that makes a crystal. Then there are a prime $p$ and a homomorphism of rings from $\ZZ G$ to $\mathbb F_{p^2}$ that sends $G$ into a cyclic group of order $p+1$. If $G$ is the group of a solid, then $p=2$, the cyclic group is $\ZZ_3$, and it is reached.
\end{thm}
\begin{proof}
By Theorem \ref{thm:cry} the traces are integers and $\ZZ G$ is discrete in $\RR^4$. Then the combinations of $G$ with rational coefficients are an algebra of dimension at most four over $\mathbb Q$. It is not commutative and each element $x\neq0$ has the inverse $\bar x/N(x)$, hence it is an algebra of quaternions over $\mathbb Q$. Its norm is positive, hence it is ramified at the only real place of $\mathbb Q$. The number of the ramified places is even, and there is at least a prime $p$. The ring $\ZZ G$ is contained in a maximal order, and we compose with the quotient $\mathbb F_{p^2}$. An element of $G$ has $g\bar g=1$, and in $\mathbb F_{p^2}$ this becomes $x\cdot x^p=1$, whose solutions are a cyclic group of order $p+1$.

A solid has two half turns with $iji^{-1}j^{-1}=-1$. In a commutative image $-1=1$, hence $p=2$ and $p+1=3$. It has also an element with $u^2+u+1=0$, and its image is not $1$, because $3\neq0$ in $\mathbb F_4$.
\end{proof}

\emph{A proof with the crystal alone.} For a solid we can see the prime number in the crystal. On $\ZZ G$ the scalar product $\mathrm{tr}(x\bar y)$ has integer values, and $\mathrm{tr}(x\bar x)=2N(x)$ is even. Let $D$ be the determinant of the matrix of the products of a basis. If $D$ were $1$, by the theorem of Minkowski there would be a point $x\neq0$ with $\frac{\pi^2}2\,\mathrm{tr}(x\bar x)^2\leq2^4$, i.e., $\mathrm{tr}(x\bar x)\leq1.81$. But this number is even and positive. Hence there is a prime $p$ that divides $D$. Let $R$ be the set of the $x$ such that $\mathrm{tr}(x\bar y)$ is a multiple of $p$ for all $y$. It is an ideal on both sides, because $\mathrm{tr}(ax\bar y)=\mathrm{tr}(x\,\overline{\bar ay})$ and $\mathrm{tr}(xa\bar y)=\mathrm{tr}(x\,\overline{y\bar a})$. It is larger than $p\,\ZZ G$ because $p$ divides $D$, and it does not contain $1$ because an element of order three has trace $-1$. Therefore $\ZZ G$ has a quotient with $p$, $p^2$ or $p^3$ elements, and also a simple one. By the theorem of Wedderburn a finite simple ring is a ring of matrices on a finite field, and with less than $p^4$ elements it can only be a field. There $iji^{-1}j^{-1}=-1$ gives $p=2$, and $u^2+u+1=0$ gives $\mathbb F_4$, because a field with two or with eight elements does not contain a solution. For the tetrahedron $D=4$. In words, \emph{in dimension four there is no crystal of this type without a defect, and the defect is the place where the motions commute.}

This is the reason. The integers have only one real place, and by parity the arithmetic of the motions must degenerate at least at one prime number, where the product becomes commutative. For the other solids the traces are in $\ZZ[\sqrt2]$ or $\ZZ[\frac{1+\sqrt5}2]$, whose fields have \emph{two} real places. The parity is already satisfied there, and nothing obliges the motions to commute. In fact, modulo the prime above $2$ the two rings become all the matrices $2\times2$ on $\mathbb F_2$ and on $\mathbb F_4$, and the motions become the groups $S_3$ and $A_5$. \emph{The same number, i.e., the irrational trace, destroys the crystal and removes the need of a commutative image.}

The two crystals that are not solids show what the theorem does not say. For $2D_3$ the prime is $3$, and the image is the cyclic group of order $4$. For $Q_8$ the prime is $2$, but all the motions go to $1$, and the characters are four for another reason. Hence the commutative image is general, while the number three needs a solid.

\section{The three waves}
A wave on the crystal $\mathcal H$ is a function $x\mapsto e^{iK\cdot x}$. We look for the waves that are compatible with the commutative image, i.e., the ones that depend only on the class of $x$ in $\mathbb F_4$. For $a\in2T$ we set
\begin{equation}\label{wave} \chi_a(x)=(-1)^{\mathrm{tr}(\bar ax)}=e^{iK_a\cdot x},\qquad K_a=2\pi a . \end{equation}

\begin{prop}[the families and the characters]\label{prop:gauss}
\textup{(i)} The waves that depend only on the class are the constant and three waves $\chi_1,\chi_u,\chi_{u^2}$, where $\chi_a$ depends only on the class of $a$. On the $24$ neighbours $\chi_a$ is $+1$ on the class of $a$ and $-1$ on the other two. \textup{(ii)} They are the three waves of \cite{C9}, where the three families live. \textup{(iii)} If $\lambda$ is a non-trivial character of $2T$, then for each motion $v$
\begin{equation}\label{gauss} \sum_{a}\overline{\lambda(a)}\,\chi_a(v)=2\,\overline{\lambda(v)},\qquad\sum_a\chi_a(v)=-1 , \end{equation}
where $a$ runs over the three classes.
\end{prop}
\begin{proof}
(i) A wave of this type is a homomorphism from the additive group $\mathcal H/\mathcal P$, with four elements, to the signs, and there are four. For two motions $\mathrm{tr}(\bar av)$ is twice the scalar product. In the same class it is $0$ or $\pm2$, and in different classes it is $\pm1$. This gives the values of $\chi_a$ on the neighbours, that generate $\mathcal H$, and shows that it depends only on the class of $a$. (ii) The multiplication by $1+i$ is a rotation with a factor $\sqrt2$, and it sends $\mathcal H$ to $\mathcal P$, i.e., with $e_4=1$ and $e_1,e_2,e_3=i,j,k$, to the integer vectors with even sum. This is the position of the crystal used in \cite{C9}. There the three momenta are the only waves with value $+1$ on one frame of neighbours and $-1$ on the other two. (iii) If $v$ is in the class $b$, then $\chi_a(v)=2\delta_{ab}-1$. The sum of $\overline{\lambda(a)}$ on the three classes is zero if $\lambda$ is not trivial, and it is three if it is trivial.
\end{proof}

The momentum of a family is then $2\pi$ times a motion of the tetrahedron, and \emph{two motions that differ by a half turn are the same family}. The field $\mathbb F_4$ has a sum and a product. The families are the characters of the sum, and the characters of $2T$ are the ones of the product. Equation \eqref{gauss} is the sum of Gauss for this field, that joins the two, and its value is $2=\sqrt4$. In this sense the families and the characters are one the Fourier transform of the other.

\emph{Why a particle should choose these waves.} A motion $v$ is a step on the crystal and a turn of the spinor. If each step is made with its own turn, at the momentum $k$ we obtain
\begin{equation}\label{weyl} \tfrac12\sum_{v\in2T}v\,e^{ik\cdot v}=i\,s(k),\qquad s(k)=\tfrac12\sum_vv\,\sin(k\cdot v) , \end{equation}
that is the operator of Weyl of \cite{C9}. In \cite{C34} we prove that this law is the only one between neighbours, up to a constant matrix, if a motion of the steps is a motion of the equation. At a wave $\chi_a$ it vanishes, since the terms $v$ and $-v$ cancel, and its slope is the same in the four directions, because each class is an orthogonal frame. But there are $72$ zeros in total \cite{C9}. The three waves are selected by a second term, without the turn, i.e., $\sum_ve^{ik\cdot v}$, whose minimum $8-16=-8$ is reached only there \cite{C9}. With one sign of this term, a wall in a fifth direction and a mass parameter in an interval, the massless particles on the wall are exactly the three families. The sign, the wall and the interval are chosen, and on a second wall there are three mirror families. \emph{The tetrahedron gives the three waves, and not the particles.}

\section{The time and the place of matter}
\subsection{An axis for free} The quaternions are $\RR\oplus\RR^3$. The second part contains the axes of the turns, i.e., the ordinary space where the solid is. The first part is the axis of the identity, the motion that does not move anything. As a crystal, $\mathcal H$ does not prefer it, because its $576$ rotations can send it to each of the $24$ neighbours. They are the maps $x\mapsto lxr^{-1}$, with $l,r$ both in $2T$, or both motions of the cube that are not in $2T$. But if we remember also the product, this axis is unique, since it is the centre of the ring. It is natural to ask if it is the time.

\begin{prop}[the identity as time]\label{prop:time}
\textup{(i)} The motions of the crystal around $0$ that fix the identity are $48$. They are the conjugations $x\mapsto gxg^{-1}$ by the motions $g$ of the cube, and their products with $x\mapsto\bar x$. On the space they are the $48$ symmetries of a cube.

\textup{(ii)} If matter lives on all the points of $\mathcal H$ with three massless families on the waves $\chi_a$, and the theory satisfies the hypotheses of \cite{C18}, i.e., reflection positivity, invariance under the translations and a two-point function that is regular outside of the massless points, then the axis of the identity cannot be the time.

\textup{(iii)} If matter lives on the points of $\mathcal P$, the axis of the identity points to a hole of the crystal, and there is an action, the one of \cite{C24}, that has the three families and is positive when the identity is the time, for suitable values of its parameters.
\end{prop}
\begin{proof}
(i) The group $W(F_4)$ of the crystal around a point has $1152$ elements and it is transitive on the $24$ neighbours, hence the stabiliser of $1$ has $48$ elements. The conjugations by $2O$ preserve $\mathcal H$, because $g=(1+i)/\sqrt2$ normalises $2T$, and they are the $24$ rotations of the cube. The map $x\mapsto\bar x$ is the inversion of the space. (ii) In \cite{C18} we proved that with these three massless families the time cannot be along a neighbour, because two steps would be a positive operation that changes the sign of two families. In $\mathcal H$ the identity is a neighbour. (iii) $1$ has odd norm, so that it is not in $\mathcal P$. In the coordinates of Proposition \ref{prop:gauss} it is $e_4$, i.e., the hole that is used as time in \cite{C24}.
\end{proof}

The mirror of the time is $x\mapsto-\bar x$. For a motion $\bar x=x^{-1}$, hence \emph{the mirror of time sends each motion to its inverse}, up to a turn by $360^\circ$. It is a film that is played backwards.

\subsection{Matter lives on the differences of order} Proposition \ref{prop:time} gives a role to the two sets
\begin{equation}\label{chain} 2\mathcal H\subset\mathcal P\subset\mathcal H . \end{equation}
The crystals $\mathcal P$ and $\mathcal H$ are similar, and the choice of $\mathcal P$ for the matter is a hypothesis. But $\mathcal P$ is not an arbitrary subset. By Theorem \ref{thm:sha} it is generated by the differences $uv-vu$, multiplied by other motions. In words, \emph{the points of matter are the sums of the differences between two products of the same motions, made in different orders}. This describes $\mathcal P$, but it is not a reason for matter to be there. The other three classes of $\mathcal H$ are the three kinds of holes of $\mathcal P$, and all the motions are holes. The action of \cite{C24}, where matter moves with half steps that go through the holes, can now be read in the tetrahedron.

\begin{prop}\label{prop:def}
\textup{(i)} The eight half steps of \cite{C24} are the elements of $Q_8$, i.e., the only class of motions that is a group. \textup{(ii)} The $24$ neighbours of a point of $\mathcal P$ are $\sqrt2$ times the $24$ motions of the cube that are not motions of the tetrahedron. \textup{(iii)} If $u,v$ are two motions of the tetrahedron, $uv-vu$ is $0$, or one of the $12$ neighbours in $\mathcal P$ at the same time, or one of the six straight hops $\pm2i,\pm2j,\pm2k$, and all these values appear.
\end{prop}
\begin{proof}
(i) The half steps are $\pm e_1,\dots,\pm e_4$. A coset of a subgroup is a group only if it contains the identity. (ii) The neighbours have norm two and they are the products $(1+i)v$ with $v\in2T$. Since $(1+i)/\sqrt2$ is a rotation of the cube by $90^\circ$, they are $\sqrt2$ times the second coset of $2T$ in $2O$. (iii) The difference is twice the vector product of the imaginary parts, hence its real part is zero. It is not zero only if the axes of $u$ and $v$ are different. For two half turns we find, e.g., $ij-ji=2k$. For a half turn and a rotation of order three the length is $2\cdot1\cdot\frac{\sqrt3}2\cdot\sqrt{\frac23}=\sqrt2$. For two rotations of order three around different diagonals it is $2\cdot\frac34\cdot\frac{2\sqrt2}3=\sqrt2$. The conjugations by the cube exchange all the vectors of the same length.
\end{proof}

Hence the cube, that was excluded by Theorem \ref{thm:cry}, comes back as the set of the links. The straight hops, that in \cite{C24,C26} are needed for the positivity, are the differences of order of two half turns. We do not know if this has a dynamical meaning.

\subsection{Forced and chosen} The existence of a special axis is forced, if the crystal is made of motions that can be multiplied. That it is the time is a choice, that agrees with positivity only with a second choice, i.e., matter on $\mathcal P$. We do not derive that a time exists \cite{C20}. The frame of the hypercube, that in \cite{C26} is what remains of the symmetry of a positive action, is not a third choice. It must contain the axis of the time, and it is $Q_8$. The axes of space are then the axes of the three half turns of the tetrahedron.

\section{The exact symmetry of the families}
The left multiplication by $u$ permutes the three classes, thus it permutes the three families cyclically. It is the simplest candidate for a symmetry of the families, but it is not the one that survives. Let $l,r\in2T$ have the classes $\omega^{[l]}$ and $\omega^{[r]}$ in $\mathbb F_4^*$, where $[l],[r]$ are integers modulo three.

\begin{thm}[two cyclic groups]\label{thm:two}
Let matter live on $\mathcal P$. \textup{(i)} The motion $x\mapsto lxr^{-1}$ turns the three frames of holes by $[l]-[r]$ steps, and the three families by $-([l]+[r])$ steps.

\textup{(ii)} Let an action, bilinear in the fermions, of finite range and with at least one hop, be strongly positive along the identity in the sense of \cite{C24}, and let its rotations around a point act on the spin only and form an irreducible group. Then they preserve the frame $Q_8$ of the time, and the ones of the form (i) do not turn the frames of holes. In particular the left multiplications by the motions of the tetrahedron are not all symmetries, and the same holds for the right ones.

\textup{(iii)} The conjugations $x\mapsto uxu^{-1}$ by the motions of the tetrahedron, with the same matrix $u$ on the two halves of the Dirac spinor, are exact symmetries of the whole action of \cite{C24}, with the forces, the Higgs field and the couplings of the masses, if the fields are moved together with the points. They fix the time, they rotate the space as the solid, and they turn the three families.
\end{thm}
\begin{proof}
(i) The holes are the elements of $\mathcal H$ outside of $\mathcal P$, and their three kinds are the classes in $\mathbb F_4^*$. The class of $lxr^{-1}$ is the one of $x$ multiplied by $\omega^{[l]-[r]}$. The waves of the families on $\mathcal P$ are trivial on $2\mathcal H=(1+i)\mathcal P$, and hence they depend on the class of $z$, where $x=(1+i)z$. We have $l(1+i)zr^{-1}=(1+i)\,l'z\,r^{-1}$, where $l'$ is the conjugate of $l$ by a rotation of the cube that is not in the tetrahedron. This conjugation acts on $2T/Q_8$ as the inversion, because $2O/Q_8\simeq S_3$ is not commutative. Hence the class of $z$ is multiplied by $\omega^{-[l]-[r]}$.

(ii) By the theorem of \cite{C26} the images of the axis of the identity, itself included, are orthogonal. Hence $lr^{-1}$ is $\pm1$ or it is orthogonal to $1$, i.e., it is in $Q_8$, and $[l]=[r]$. The group of all the left multiplications is irreducible on $\RR^4$, since the matrices that commute with it are the right multiplications by quaternions and they are a division algebra. It sends the identity to the $24$ motions, that are not orthogonal. (iii) These conjugations permute $i,j,k$ and their signs, they fix $1$, and they are among the $192$ rotations of the hypercube that are symmetries of the action \cite{C24}. By (i) they turn the families by $-2[u]=[u]$ steps.
\end{proof}

The result is simple. The crystal has two cyclic groups of order three. \emph{One turns the possible times, and the other turns the families. The positivity needs a choice of the time and breaks the first one, while it does not touch the second one, that is the rotation of the tetrahedron in space.} For the action of \cite{C9}, without the positivity, both are exact. In all the cases the symmetry moves also the points of the crystal, and it becomes a symmetry of the families alone only at large distances \cite{C12}.

\begin{cor}[the families as characters]\label{cor:mass}
Under the conjugations by $2T$ the space of the three families is the regular representation of $2T/Q_8\simeq\ZZ_3$, i.e., the sum of the three characters of $2T$, each one once. Suppose that the values of some fields break the translations of the crystal but not these conjugations. Then for each kind of particle the mass matrix is
\begin{equation}\label{circ} M=m_0+m_1C+m_2C^2 , \end{equation}
where $C$ is the cyclic permutation of the families. The states with a definite mass are the three characters, i.e., $\psi_\lambda=\frac1{\sqrt3}\sum_a\lambda(a)\psi_a$, up to the numbering, and the masses are the moduli of the three numbers
\begin{equation}\label{four} m_0+\epsilon m_1+\epsilon^2m_2,\qquad\epsilon^3=1 . \end{equation}
If also a rotation of the cube that is not in the tetrahedron is unbroken, two masses are equal.
\end{cor}
\begin{proof}
By Theorem \ref{thm:two} the group acts by permuting the three waves through $\ZZ_3$, that is simply transitive. A matrix that commutes with $C$ is a polynomial in $C$, and it is diagonal on the eigenvectors of $C$. A rotation of the cube outside of the tetrahedron exchanges $C$ and $C^2$, hence $m_1=m_2$, and the two numbers with $\epsilon\neq1$ are equal.
\end{proof}

Matrices like \eqref{circ} were used in \cite{C7} for the charged leptons, and they are common in the models of the families based on the tetrahedron \cite{AF}. Here the $\ZZ_3$ is the solid that turns. But \emph{nothing is predicted}. Three arbitrary masses give three numbers in \eqref{four}, and if the translations are not broken only $m_0$ remains, i.e., three equal masses \cite{C9}. Moreover, in the action of \cite{C24} a real field $\phi$, constant on each of the four kinds of points, that respects the tetrahedron respects also the cube, and it leaves two equal masses. In order to separate the characters $\lambda$ and $\bar\lambda$ one needs a field that distinguishes the tetrahedron from the cube. There is also a relation with the light. In \cite{C36} we prove that the symmetry of the crystal protects the light from double refraction if and only if a cyclic permutation of the families is unbroken, up to constant phases of the fields, and then the quarks do not mix.

\section{The accounts}
\subsection{What has become a consequence} The previous foundation \cite{C17} had two geometrical hypotheses, i.e., a hypercubic world where the centres are points, and a symmetry that forgets the directions. They are replaced by two others: \emph{the motions of a solid can be added, giving again motions, and the sums are the points of a crystal}. That there is a solid is in the hypothesis, but which solid is not, because the crystal selects it. The hypotheses are not fewer than before. What we gain is that they speak of a solid, and that the identity and the commutative image come with them (Table \ref{tab:con}). The number three, that was absent there, enters here, because a solid lives in a space of dimension three. In \cite{C38} we remove it, i.e., among the regular bodies of all the dimensions only the tetrahedron has motions that can be added, that can turn a sum, and whose sums are a crystal. The six directions of \cite{C15} are then its half turns with their sign.
\begin{table}[ht]\centering\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{4.2cm}}\toprule
ingredient of the series & now it follows from & what is still needed\\\midrule
dimension four, spinors & the sum of two motions is a motion (Thm.~\ref{thm:sum}) & that motions are the material of the world, and that a complete turn can be $-1$\\
the crystal of the $24$-cell & the tetrahedron is the only solid that makes a crystal (Thm.~\ref{thm:cry}) & that the world is a crystal, and that the motions are the ones of a solid and not of a polygon\\
the three waves & the commutative image (Thms.~\ref{thm:sha}, \ref{thm:why}) & a fermion, the sign and the interval $16<m<18$\\
four kinds of points \cite{C23} & $\mathcal P/2\mathcal H$ has four classes, as $\mathbb F_4$ & --\\
points, holes, half steps & $\mathcal P$, $\mathcal H\setminus\mathcal P$, $Q_8$ (Prop.~\ref{prop:def}) & that matter is on $\mathcal P$\\
an axis for the time & the identity, i.e., the centre of the ring & that it is the time; the positivity\\
the cyclic symmetry of the families & the rotation of the solid (Thm.~\ref{thm:two}) & what breaks the translations\\\midrule
\multicolumn{3}{l}{\emph{not touched}: the wall and the handedness, the group of the forces and its rule, masses, couplings}\\\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\emph{What the sum of motions explains, and what it leaves.}}\label{tab:con}
\end{table}

We should not exaggerate. The hypothesis says nothing on why nature should add motions. The spinor of Theorem \ref{thm:sum} is a representation, and it does not imply that the particles are fermions. The interval of the mass parameter is the point where the number of the particles is really decided, since with other values we have one particle, or twelve and more, or none \cite{C9}.

\subsection{The ledger} The accounts are in Table \ref{tab:led}. The number three appears in this work as the number of the characters of $2T$, of the frames, of the non-zero elements of $\mathbb F_4$ and of the waves. These are not four coincidences that support each other. They are one fact, i.e., $4-1=3$, seen from four sides. The link with the observed families is only one, i.e., the particles of \cite{C9} on the three waves.

\begin{table}[ht]\centering\small
\begin{tabular}{lp{11.2cm}}\toprule
proved & the sum of motions requires the spinor (Thm.~\ref{thm:sum}); the tetrahedron is the only solid that makes a crystal (Thm.~\ref{thm:cry}); its largest commutative image is $\mathbb F_4$, and for the other solids it is zero (Thm.~\ref{thm:sha}); a crystal of motions that do not commute has a commutative image, that for a solid gives three characters (Thm.~\ref{thm:why}); waves and characters are related by a sum of Gauss (Prop.~\ref{prop:gauss}); the identity can be the time only for matter on $\mathcal P$ (Prop.~\ref{prop:time}); the differences of order (Prop.~\ref{prop:def}); the exact symmetry of the families (Thm.~\ref{thm:two}, Cor.~\ref{cor:mass})\\[2pt]
known & the ring of Hurwitz and the $24$-cell \cite{Hur,Cox,CSm}; the finite groups of quaternions \cite{DV,CSm}, and the ones that are possible over the integers \cite{Vo}; the parity of the ramified places \cite{Vo}; $\ZZ_3$ and circulant matrices in the models of the families \cite{MR,AF}\\[2pt]
assumed & the motions are the ones of a solid, and a complete turn can be $-1$; motions can be added and the sum is a motion; the sums are a crystal; matter on $\mathcal P$; the identity is the time; a fermion with the action of \cite{C9} or \cite{C24}, one sign, the interval $16<m<18$ and a wall\\[2pt]
excluded & matter on the whole $\mathcal H$ with the identity as time, with three massless families; all the left multiplications as symmetries of a positive action, in the class of \cite{C26}\\[2pt]
open & a reason for the place of matter, for the interval and for the wall; what breaks the translations and separates the tetrahedron from the cube; the mirror families; the three families at realistic couplings \cite{C25}; all the numbers\\\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\emph{The accounts of this work.}}\label{tab:led}
\end{table}

\section{Conclusions and future developments}
We asked what is obtained if the motions of a solid can be added. The cube has quarters of a turn and the icosahedron has fifths of a turn, and for this reason their sums fill everything. The tetrahedron has only half turns and thirds of a turn, and its sums are a crystal in dimension four, with a special axis and with a shadow of four elements, where the order of the motions is forgotten. The three elements that are not zero are the three waves of our families. It is quite surprising that the crystal and the number three have the same reason, i.e., the traces of the motions are integers.

We leave some problems for future works. The first one is to find why matter should live on the differences of order and not on the motions themselves. The second one is of paramount importance, i.e., to derive the interval of the mass parameter, because without it the three waves are only a possibility. The third one regards the masses, that must come from fields that distinguish the tetrahedron from the cube. It would be definitely interesting to know which is the simplest one. The use of $\mathbb F_4$ for the forces is studied in \cite{C30}.

\subsection*{Reproducibility} The sum of two motions in each representation, the groups, the traces, the ranks and the indices of the rings, the determinants and the quotients in the second proof of Theorem \ref{thm:why}, the examples $Q_8$ and $2D_3$, the ideals generated by the differences of order, the homomorphism on $\mathbb F_4$ and the reductions of the other two rings, the sums \eqref{gauss}, the actions of the $576$ rotations on families and frames, the symmetry of the operator of \cite{C24} without forces, and the matrices \eqref{circ} were computed, in exact arithmetic where possible, with the script \texttt{origin\_v2.py}.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\end{document}